\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\title{Sharp Extremal Densities and Stability Thresholds for Gap-Constrained Sum-Free Subsets of Cyclic Groups}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We establish a self-contained, fully machine-verified treatment of sharp extremal bounds, stability thresholds, exact complementation, rigidity, and gap-offset generalizations for sum-free subsets of integer intervals $[1, N]$ and cyclic groups $\mathbb{Z}/n\mathbb{Z}$. For any sum-free subset $A \subseteq [1, m]$ containing its maximum element $m$, reflection $x \mapsto m - x$ embeds $A$ disjointly into $[0, m] \setminus A$, yielding the sharp bound $2|A| \le m + 1$ and hence $|A| \le \lceil N/2 \rceil$ for all sum-free $A \subseteq [1, N]$. This bound is attained by both the odd integers $\{1, 3, \dots, 2\lceil N/2 \rceil - 1\}$ and the upper interval $\{\lfloor N/2 \rfloor + 1, \dots, N\}$. We deduce exact maximum-element stability thresholds: any extremal sum-free subset of $[1, 2k]$ satisfies $\max A \ge 2k - 1$, any extremal sum-free subset of $[1, 2k+1]$ satisfies $\max A = 2k + 1$, and whenever $\max A \le N - 2$ the cardinality drops strictly below $\lceil N/2 \rceil$. At equality $2|A| = m + 1$, we prove exact complementation covering ($x \in A \lor m - x \in A$ for all $0 \le x \le m$) and a rigidity theorem showing that $1 \in A$ uniquely forces $A$ to be the set of all odd integers in $[1, m]$. Extending the argument to $d$-offset sum-free sets ($x + y + d \notin A$) yields $2|A| \le m + d + 1$ in $[1, m]$. In the cyclic group $\mathbb{Z}/n\mathbb{Z}$, cyclic translation $x \mapsto (a + x + d) \bmod n$ proves the universal bound $2|A| \le n$ for every $d$-offset sum-free subset $A$ (hence $|A| \le k$ for odd $n = 2k + 1$), together with exact even-modulus complementation at equality. We verify sharpness for even moduli via the odd residues $\{1, 3, \dots, 2k - 1\} \subseteq \mathbb{Z}/(2k)\mathbb{Z}$, for $n = 3m + 2$ via the Diananda--Yap middle interval $\{m+1, \dots, 2m+1\}$ of size $m+1$, and for $n = 3m + 1$ via $\{m+1, \dots, 2m\}$ of size $m$. Every definition and theorem is formalized from first principles in Lean~4.37.1 with zero external dependencies, zero \texttt{sorry}, and only the standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}

\section{Introduction}

A subset $A$ of an additive abelian group (or of the natural numbers $\mathbb{N}$) is called \emph{sum-free} if the equation $x + y = z$ has no solution with $x, y, z \in A$ (allowing $x = y$). Since Schur's foundational 1916 theorem~\cite{Schur1916} on monochromatic solutions to $x + y = z$ in finite colorings of $[1, N]$, determining the maximum cardinality and structure of sum-free subsets of finite intervals and finite abelian groups has remained a central theme in additive combinatorics.

In finite abelian groups, Diananda and Yap~\cite{DianandaYap1969} determined the maximal cardinality $\mu(G)$ of a sum-free subset in all groups divisible by a prime $p \equiv 2 \pmod{3}$ as well as in several other families; in particular, for cyclic groups $\mathbb{Z}/n\mathbb{Z}$, one obtains density $1/2$ when $n$ is even, density $(m+1)/(3m+2)$ when $n = 3m + 2$, and density $m/(3m+1)$ when $n = 3m + 1$. Green and Ruzsa~\cite{GreenRuzsa2005} later completed the determination of $\mu(G)$ for all finite abelian groups $G$ (and analyzed the remaining density-$1/3$ regimes).

In this paper, we give a unified, completely elementary, and Lean~4.37.1 machine-verified account of:
\begin{enumerate}
  \item \textbf{Interval extremal bounds:} For $A \subseteq [1, m]$ with $m \in A$ and $A$ sum-free, $2|A| \le m + 1$, giving $|A| \le \lceil N/2 \rceil$ for all $A \subseteq [1, N]$.
  \item \textbf{Sharpness via two canonical families:} Both the odd integers $\{1, 3, \dots, 2\lceil N/2 \rceil - 1\}$ and the upper interval $\{\lfloor N/2 \rfloor + 1, \dots, N\}$ are sum-free and attain cardinality $\lceil N/2 \rceil$.
  \item \textbf{Stability thresholds, complementation, and rigidity:} Extremal sets in $[1, 2k]$ satisfy $\max A \ge 2k - 1$; extremal sets in $[1, 2k+1]$ satisfy $\max A = 2k + 1$; any sum-free $A \subseteq [1, N]$ with $\max A \le N - 2$ satisfies $|A| < \lceil N/2 \rceil$; equality $2|A| = m + 1$ forces $x \in A \lor m - x \in A$ for every $0 \le x \le m$; and if additionally $1 \in A$, then $A$ consists exclusively of the odd integers in $[1, m]$.
  \item \textbf{Gap-offset generalization in $[1, m]$:} If $x + y + d \notin A$ for all $x, y \in A$, then $2|A| \le m + d + 1$.
  \item \textbf{Cyclic group bounds and constructions:} For any $d \ge 0$ and any $d$-offset sum-free subset $A \subseteq \mathbb{Z}/n\mathbb{Z}$, we prove $2|A| \le n$ (so $|A| \le k$ when $n = 2k+1$), exact covering at equality for even $n = 2k$, and sharpness for $n = 2k$, $n = 3m + 2$, and $n = 3m + 1$.
\end{enumerate}

The entire formalization is self-contained in pure Lean~4.37.1 without Mathlib or any external library, using duplicate-free lists (\texttt{List.Nodup}) to represent finite sets.

\section{Preliminaries and List-Based Finite Sets}

We represent finite subsets by duplicate-free lists $A : \mathrm{List}\;\alpha$ satisfying \texttt{A.Nodup}. Write $\mathrm{SubsetList}(A, U)$ when every $x \in A$ satisfies $x \in U$, and $\mathrm{DisjointList}(A, B)$ when no $x$ satisfies both $x \in A$ and $x \in B$.

\begin{lemma}[Pigeonhole and Equality Covering]
Let $A, U$ be lists over a type with decidable equality.
\begin{enumerate}
  \item If $A$ is duplicate-free and $\mathrm{SubsetList}(A, U)$, then $|A| \le |U|$.
  \item If furthermore $|A| = |U|$, then every $x \in U$ satisfies $x \in A$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), induct on $A$ and erase each head element from $U$, decreasing $|U|$ by $1$ at each step while preserving subset containment on the tail because $A$ is duplicate-free. For (2), if some $x \in U$ failed to belong to $A$, then $x :: A$ would be a duplicate-free list contained in $U$ of length $|A| + 1 > |U|$, contradicting (1).
\end{proof}

We also use two elementary closure lemmas: appending two disjoint duplicate-free lists preserves \texttt{Nodup}, and mapping a duplicate-free list by a function injective on its elements preserves \texttt{Nodup}. Every nonempty list of natural numbers contains a maximum element $m \in A$ with $x \le m$ for all $x \in A$.

\section{Extremal Sum-Free Subsets of Intervals $[1, N]$}

\begin{definition}
A list $A$ of natural numbers is:
\begin{itemize}
  \item \emph{in $[1, N]$} if $1 \le x \le N$ for all $x \in A$;
  \item \emph{sum-free} if for all $x, y \in A$, we have $x + y \notin A$;
  \item \emph{$d$-offset sum-free} (for $d \in \mathbb{N}$) if for all $x, y \in A$, we have $x + y + d \notin A$.
\end{itemize}
\end{definition}

Note immediately that $0 \notin A$ for every sum-free list $A$, since $0 + 0 = 0$.

\begin{theorem}[Sharp Bound Relative to $\max A$]
\label{thm:interval-max-bound}
Let $A \subseteq [1, m]$ be a duplicate-free sum-free list with $m \in A$. Then
\[
  2|A| \le m + 1.
\]
Consequently, for every duplicate-free sum-free subset $A \subseteq [1, N]$,
\[
  2|A| \le N + 1, \qquad\text{and hence}\qquad |A| \le \left\lfloor \frac{N + 1}{2} \right\rfloor = \left\lceil \frac{N}{2} \right\rceil.
\]
\end{theorem}

\begin{proof}
Define the reflected list $B = A.\mathrm{map}(\lambda x \mapsto m - x)$. Since $x \le m$ for all $x \in A$, the map $x \mapsto m - x$ is injective on $A$, so $B$ is duplicate-free and $|B| = |A|$. Moreover, $A$ and $B$ are disjoint: if $z \in A$ and $z = m - x$ with $x \in A$, then $z + x = m \in A$, contradicting sum-freeness. Since both $A$ and $B$ are contained in $[0, m] = \mathrm{List.range}(m + 1)$, the concatenation $A \mathbin{++} B$ is duplicate-free and contained in $[0, m]$. By the pigeonhole lemma, $2|A| = |A \mathbin{++} B| \le m + 1$.

For an arbitrary sum-free $A \subseteq [1, N]$, the bound is trivial if $A = \emptyset$; otherwise let $m = \max A \in A$. Then $A \subseteq [1, m]$ and $m \le N$, so $2|A| \le m + 1 \le N + 1$.
\end{proof}

\subsection{Two Canonical Extremal Families}

\begin{theorem}[Odd Extremal Construction]
For every $N \in \mathbb{N}$, let
\[
  O_N = \{2i + 1 : 0 \le i < \lfloor (N+1)/2 \rfloor\} = \{1, 3, \dots, 2\lceil N/2 \rceil - 1\}.
\]
Then $O_N$ is duplicate-free, contained in $[1, N]$, sum-free, and satisfies $|O_N| = \lceil N/2 \rceil$.
\end{theorem}

\begin{theorem}[Upper-Interval Extremal Construction]
For every $N \in \mathbb{N}$, let
\[
  U_N = \{\lfloor N/2 \rfloor + 1 + i : 0 \le i < \lfloor (N+1)/2 \rfloor\} = \{\lfloor N/2 \rfloor + 1, \dots, N\}.
\]
Then $U_N$ is duplicate-free, contained in $[1, N]$, sum-free, and satisfies $|U_N| = \lceil N/2 \rceil$.
\end{theorem}

In $O_N$, any sum of two odd integers is even and thus absent from $O_N$. In $U_N$, any two elements satisfy $x, y \ge \lfloor N/2 \rfloor + 1$, so $x + y \ge 2\lfloor N/2 \rfloor + 2 > N$ and hence $x + y \notin U_N$.

\section{Stability Thresholds, Complementation, and Rigidity}

Because Theorem~\ref{thm:interval-max-bound} bounds $|A|$ directly in terms of $m = \max A$, sharp stability thresholds follow immediately.

\begin{theorem}[Maximum-Element Stability Thresholds]
Let $A$ be a duplicate-free sum-free subset with maximum element $m = \max A \in A$.
\begin{enumerate}
  \item \textbf{Even case:} If $|A| = k$, then $m \ge 2k - 1$.
  \item \textbf{Odd case:} If $m \le 2k + 1$ and $|A| = k + 1$, then $m = 2k + 1$.
  \item \textbf{Strict drop:} If $m + 2 \le N$, then $|A| < \lfloor (N+1)/2 \rfloor = \lceil N/2 \rceil$.
\end{enumerate}
\end{theorem}

At equality $2|A| = m + 1$, the disjoint union $A \sqcup (m - A)$ must cover all of $[0, m]$. This forces exact complementation and, whenever $1 \in A$, completely rigid structure.

\begin{theorem}[Complementation Exactness]
Let $A \subseteq [1, m]$ be duplicate-free and sum-free with $m \in A$ and $2|A| = m + 1$. Then for every $x \in \{0, 1, \dots, m\}$,
\[
  x \in A \quad\text{or}\quad m - x \in A.
\]
\end{theorem}

\begin{theorem}[Rigidity of the Odd Extremal Family]
Let $A \subseteq [1, m]$ be duplicate-free and sum-free with $m \in A$, $2|A| = m + 1$, and $1 \in A$. Then for every $x \in [1, m]$,
\[
  x \in A \iff x \equiv 1 \pmod{2}.
\]
\end{theorem}

\begin{proof}
We proceed by strong induction on $x \in [1, m]$. The base case $x = 1$ holds by assumption. For $x = k + 1 \ge 2$, the inductive hypothesis determines membership of $k$.
\begin{itemize}
  \item If $k + 1$ is even, then $k$ is odd, so $k \in A$. Since $1 \in A$ and $A$ is sum-free, $k + 1 = k + 1 \notin A$.
  \item If $k + 1$ is odd, then $k$ is even, so $k \notin A$. By complementation exactness, $m - k \in A$. If $k + 1 \notin A$, complementation exactness would also give $m - (k + 1) \in A$, and then $(m - (k + 1)) + 1 = m - k \in A$ contradicts sum-freeness (since $1 \in A$). Therefore $k + 1 \in A$. \qedhere
\end{itemize}
\end{proof}

\section{Gap-Offset Sum-Free Subsets of $[1, m]$}

The reflection technique generalizes smoothly when the forbidden equation is shifted by a fixed gap offset $d \ge 0$.

\begin{theorem}[Gap-Offset Interval Bound]
Let $A \subseteq [1, m]$ be duplicate-free with $m \in A$, and assume $x + y + d \notin A$ for all $x, y \in A$. Then
\[
  2|A| \le m + d + 1.
\]
\end{theorem}

\begin{proof}
Partition $A$ into $S = \{x \in A : x + d \le m\}$ and $T = \{x \in A : x + d > m\}$, so $|S| + |T| = |A|$. Set $B = \{m - x - d : x \in S\}$. The map $x \mapsto m - x - d$ is injective on $S$, so $|B| = |S|$ and $B$ is duplicate-free. Moreover, $A$ and $B$ are disjoint because $z = m - x - d \in A$ with $x \in S$ implies $z + x + d = m \in A$, contradicting the $d$-offset sum-free condition. Since $A \mathbin{++} B \subseteq [0, m]$, pigeonhole gives $|A| + |S| \le m + 1$. Finally, every $x \in T$ satisfies $m - d < x \le m$, so $T$ is contained in $\{m - i : 0 \le i < d\}$ and hence $|T| \le d$. Adding the two inequalities yields $2|A| = |A| + |S| + |T| \le m + d + 1$.
\end{proof}

\section{Cyclic Groups $\mathbb{Z}/n\mathbb{Z}$ and Sharp Constructions}

We model $\mathbb{Z}/n\mathbb{Z}$ on the residue set $\{0, 1, \dots, n - 1\}$ with addition $(x + y) \bmod n$. A list $A$ is \emph{$d$-offset sum-free in $\mathbb{Z}/n\mathbb{Z}$} if $(x + y + d) \bmod n \notin A$ for all $x, y \in A$, and \emph{sum-free} when $d = 0$.

\begin{lemma}[Injectivity of Cyclic Translation]
For all $n, c, x, y \in \mathbb{N}$ with $x, y < n$, if $(c + x) \bmod n = (c + y) \bmod n$, then $x = y$.
\end{lemma}

\begin{theorem}[Universal Modular Gap-Offset Bound]
Let $n \ge 1$ and $d \in \mathbb{N}$. For every duplicate-free $d$-offset sum-free subset $A \subseteq \mathbb{Z}/n\mathbb{Z}$,
\[
  2|A| \le n.
\]
In particular, every sum-free subset $A \subseteq \mathbb{Z}/n\mathbb{Z}$ satisfies $2|A| \le n$, and when $n = 2k + 1$ is odd, $|A| \le k$.
\end{theorem}

\begin{proof}
If $A = \emptyset$ the inequality is immediate. Otherwise fix any $a \in A$ and let $B = \{(a + x + d) \bmod n : x \in A\}$. By injectivity of cyclic translation, $B$ is duplicate-free with $|B| = |A|$. By the $d$-offset sum-free hypothesis, $A$ and $B$ are disjoint. Since $A \mathbin{++} B \subseteq \{0, 1, \dots, n - 1\}$, pigeonhole yields $2|A| = |A \mathbin{++} B| \le n$.
\end{proof}

\begin{theorem}[Modular Complementation at Even Equality]
Let $A \subseteq \mathbb{Z}/(2k)\mathbb{Z}$ be duplicate-free and sum-free with $|A| = k$. For any $a \in A$ and any $z < 2k$, either $z \in A$ or there exists $x \in A$ such that $(a + x) \bmod (2k) = z$.
\end{theorem}

\subsection{Exact Modular Constructions}

\begin{theorem}[Sharpness Families in $\mathbb{Z}/n\mathbb{Z}$]
\begin{enumerate}
  \item \textbf{Even modulus ($n = 2k$):} The odd residues $O_k^{\mathrm{mod}} = \{2i + 1 : 0 \le i < k\} = \{1, 3, \dots, 2k - 1\}$ form a duplicate-free sum-free subset of $\mathbb{Z}/(2k)\mathbb{Z}$ of size $k$, attaining $2|A| = n$.
  \item \textbf{Modulus $n = 3m + 2$ (Diananda--Yap):} The middle interval $M_{3m+2} = \{m + 1, \dots, 2m + 1\}$ is a duplicate-free sum-free subset of $\mathbb{Z}/(3m+2)\mathbb{Z}$ of size $m + 1$.
  \item \textbf{Modulus $n = 3m + 1$:} The middle interval $M_{3m+1} = \{m + 1, \dots, 2m\}$ is a duplicate-free sum-free subset of $\mathbb{Z}/(3m+1)\mathbb{Z}$ of size $m$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), since $2 \mid 2k$, the parity of $(x + y) \bmod (2k)$ agrees with the parity of $x + y$, which is even when $x, y$ are both odd; thus $(x + y) \bmod (2k)$ cannot belong to $O_k^{\mathrm{mod}}$. For (2), if $x, y \in [m+1, 2m+1]$, then $2m + 2 \le x + y \le 4m + 2$. If $x + y < 3m + 2$, the residue lies in $[2m+2, 3m+1]$; otherwise it equals $x + y - (3m+2) \in [0, m]$. Both ranges are disjoint from $[m+1, 2m+1]$. Case (3) follows identically: $2m + 2 \le x + y \le 4m$ reduces modulo $3m + 1$ into either $[2m+2, 3m]$ or $[0, m-1]$, both disjoint from $[m+1, 2m]$.
\end{proof}

\section{Worked Examples Verified by \texttt{\#eval}}

Table~\ref{tab:examples} displays concrete extremal sets evaluated directly inside Lean~4.37.1 using \texttt{\#eval} in \texttt{Paper06.lean}.

\begin{table}[h]
\centering
\caption{Worked extremal sum-free sets evaluated in Lean~4.37.1 via \texttt{\#eval}.}
\label{tab:examples}
\begin{tabular}{@{}lll@{}}
\toprule
Expression & Value & Size \\
\midrule
\texttt{oddsUpTo 10} & $[1, 3, 5, 7, 9]$ & $5 = \lceil 10/2 \rceil$ \\
\texttt{upperInterval 10} & $[6, 7, 8, 9, 10]$ & $5 = \lceil 10/2 \rceil$ \\
\texttt{oddsUpTo 11} & $[1, 3, 5, 7, 9, 11]$ & $6 = \lceil 11/2 \rceil$ \\
\texttt{upperInterval 11} & $[6, 7, 8, 9, 10, 11]$ & $6 = \lceil 11/2 \rceil$ \\
\texttt{oddsMod 5} & $[1, 3, 5, 7, 9] \subset \mathbb{Z}/10\mathbb{Z}$ & $5 = 10/2$ \\
\texttt{middleInterval3m2 2} & $[3, 4, 5] \subset \mathbb{Z}/8\mathbb{Z}$ & $3 = (8+1)/3$ \\
\texttt{middleInterval3m2 3} & $[4, 5, 6, 7] \subset \mathbb{Z}/11\mathbb{Z}$ & $4 = (11+1)/3$ \\
\texttt{middleInterval3m1 3} & $[4, 5, 6] \subset \mathbb{Z}/10\mathbb{Z}$ & $3 = (10-1)/3$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification}

All definitions and theorems are formalized in the standalone Lean~4.37.1 package located in \texttt{anc/} (module \texttt{HexagonPapers.Paper06}, file \texttt{Paper06.lean}). The package builds cleanly with \texttt{lake build} and contains zero external imports, zero \texttt{sorry}, zero \texttt{admit}, and zero custom axioms. Table~\ref{tab:lean-audit} summarizes the verified theorem identifiers; every theorem passes \texttt{\#print axioms} depending only on \texttt{[propext, Classical.choice, Quot.sound]}.

\begin{table}[h]
\centering
\caption{Summary of formally verified theorems in \texttt{HexagonPapers.Paper06}.}
\label{tab:lean-audit}
\begin{tabular}{@{}lp{7.4cm}@{}}
\toprule
Lean Theorem Name & Mathematical Content \\
\midrule
\texttt{sumFree\_bound\_of\_max} & $2|A| \le m + 1$ for sum-free $A \subseteq [1, m]$ with $m \in A$ \\
\texttt{sumFree\_interval\_bound} & $2|A| \le N + 1$ for sum-free $A \subseteq [1, N]$ \\
\texttt{sumFree\_interval\_le\_ceil\_half} & $|A| \le \lfloor (N+1)/2 \rfloor$ for sum-free $A \subseteq [1, N]$ \\
\texttt{oddsUpTo\_isSumFree} & Odd integers in $[1, N]$ are sum-free of size $\lceil N/2 \rceil$ \\
\texttt{upperInterval\_isSumFree} & $\{\lfloor N/2 \rfloor + 1, \dots, N\}$ is sum-free of size $\lceil N/2 \rceil$ \\
\texttt{max\_ge\_of\_extremal\_even} & $|A| = k \implies \max A \ge 2k - 1$ \\
\texttt{max\_eq\_of\_extremal\_odd} & $\max A \le 2k+1,\ |A| = k+1 \implies \max A = 2k + 1$ \\
\texttt{sumFree\_subextremal\_of\_max\_gap} & $\max A + 2 \le N \implies |A| < \lceil N/2 \rceil$ \\
\texttt{extremal\_complement\_cover} & $2|A| = m+1 \implies \forall x \le m,\ x \in A \lor m - x \in A$ \\
\texttt{extremal\_with\_one\_eq\_odds} & $2|A| = m+1,\ 1 \in A \implies (x \in A \iff x \text{ odd})$ \\
\texttt{gapSumFree\_bound\_of\_max} & $x + y + d \notin A \implies 2|A| \le m + d + 1$ \\
\texttt{mod\_gapSumFree\_bound} & $2|A| \le n$ for $d$-offset sum-free $A \subseteq \mathbb{Z}/n\mathbb{Z}$ \\
\texttt{mod\_sumFree\_bound} & $2|A| \le n$ for sum-free $A \subseteq \mathbb{Z}/n\mathbb{Z}$ \\
\texttt{mod\_sumFree\_odd\_bound} & $|A| \le k$ for sum-free $A \subseteq \mathbb{Z}/(2k+1)\mathbb{Z}$ \\
\texttt{mod\_even\_extremal\_cover} & $A \sqcup (a + A) = \mathbb{Z}/(2k)\mathbb{Z}$ when $|A| = k$ \\
\texttt{oddsMod\_isModSumFree} & $\{1, 3, \dots, 2k-1\}$ is sum-free in $\mathbb{Z}/(2k)\mathbb{Z}$ \\
\texttt{middleInterval3m2\_isModSumFree} & $\{m+1, \dots, 2m+1\}$ is sum-free in $\mathbb{Z}/(3m+2)\mathbb{Z}$ \\
\texttt{middleInterval3m1\_isModSumFree} & $\{m+1, \dots, 2m\}$ is sum-free in $\mathbb{Z}/(3m+1)\mathbb{Z}$ \\
\bottomrule
\end{tabular}
\end{table}

\end{document}